\pdfoutput=1
\pdftrailerid{}
\documentclass[10pt]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{lmodern}
\usepackage{booktabs}
\usepackage{url}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue]{hyperref}

\DeclareUrlCommand\code{\urlstyle{tt}}
\makeatletter
\g@addto@macro\UrlBreaks{\do\_}
\makeatother

\hypersetup{
  pdftitle={A formally verified lower bound R(6,6;5) >= 86 from an AGL(1,83)-invariant colouring},
  pdfauthor={whetstone-math},
}

\newtheorem{theorem}{Theorem}

\newcommand{\F}{\mathbb{F}}
\newcommand{\AGL}{\mathrm{AGL}}

\title{\bfseries A formally verified lower bound $R(6,6;5)\ge 86$\\ from an $\AGL(1,83)$-invariant colouring}

\author{\texttt{whetstone-math}\thanks{Verifiable research alias; public cryptographic identity commitment SHA-256 \texttt{ee2c1eec...2070981} recorded in \texttt{IDENTITY\_COMMITMENT.txt}.}}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We exhibit an explicit $\AGL(1,83)$-invariant $2$-colouring of the $5$-element subsets of $\F_{83}\cup\{\infty_1,\infty_2\}$ ($85$ vertices) with no monochromatic $6$-element subset in either colour, establishing $R(6,6;5)\ge 86$. This strictly improves Radziszowski's Dynamic Survey bound $R(6,6;5)\ge 72$ (DS1, revision~\#18) and the prior record $R(6,6;5)\ge 84$ of Lysenst{\o}en (arXiv:2611.25143). The theorem is stated directly on \texttt{Fin 85} without symmetry hypotheses and formally proved in Lean~4 (\texttt{v4.34.1} with Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}, standard axioms only), verified end-to-end by the dual-kernel Lean \texttt{comparator} tool (both the \texttt{nanoda} kernel and the Lean default kernel, under a read-only sandbox with toolchain path allowances), \texttt{leanchecker}, and a standalone Python verifier checking all $\binom{83}{3}=91{,}881$ normalized triples and $\binom{83}{4}=1{,}837{,}620$ normalized $6$-subsets. Complete artifacts are archived at \url{https://doi.org/10.5281/zenodo.24835200} and \url{https://github.com/outside-context/ramsey-6-6-5} (tag \texttt{v1.0.0}).
\end{abstract}


\section{Result and Context}

For integers $k,l>t\ge 2$, the $t$-uniform hypergraph Ramsey number $R(k,l;t)$ is the least integer $n$ such that every $2$-colouring of the $t$-element subsets of an $n$-element set contains either a $k$-subset all of whose $t$-subsets have colour~$0$, or an $l$-subset all of whose $t$-subsets have colour~$1$.

For $R(6,6;5)$, Radziszowski's Dynamic Survey~\cite[Section~7.1(f)]{survey} records the lower bound $R(6,6;5)\ge 72$. In November~2026, Lysenst{\o}en~\cite[Theorem~3]{lys25143} constructed an affine-invariant colouring on $\F_{83}$ establishing $R(6,6;5)\ge 84$, which was independently formalized in Lean~4 by Goldstick~\cite{goldstick}. Subsequent hypergraph Ramsey deposits~\cite{lys00040,hashimoto,veilleur,he} did not improve $R(6,6;5)$. By adjoining two $\AGL(1,83)$-fixed points to $\F_{83}$, we obtain an $85$-vertex colouring with no monochromatic $6$-subset.

\begin{theorem}\label{thm:main}
$R(6,6;5)\ge 86$.
\end{theorem}

Theorem~\ref{thm:main} is a lower bound only; no upper bound or optimality claim is made.

\section{The \texorpdfstring{$\AGL(1,83)+2$}{AGL(1,83)+2} Construction}

Let $p=83$ and let $V=\F_{83}\cup\{\infty_1,\infty_2\}$ be the $85$-element set identified with \code{Fin 85} via $0,\dots,82\in\F_{83}$, $\infty_1=83$, and $\infty_2=84$. The affine general linear group
\[
G \;=\; \AGL(1,83) \;=\; \{\, x \mapsto ax + b \;:\; a\in\F_{83}^\times,\; b\in\F_{83} \,\},
\qquad |G| = 83\cdot 82 = 6{,}806,
\]
acts sharply $2$-transitively on $\F_{83}$ and fixes $\infty_1$ and $\infty_2$ pointwise.

Every $5$-subset $e\subset V$ contains at least three elements of $\F_{83}$. Choosing any two distinct finite elements $u,v\in e\cap\F_{83}$, the unique affine map $g\in G$ with $g(u)=0$ and $g(v)=1$ sends $e$ to a normalized $5$-subset $\{0,1,a,b,c\}$ with $2\le a<b<c<85$. There are exactly $\binom{83}{3}=91{,}881$ such normalized triples $(a,b,c)$, which partition under the action of $G$ on all $\binom{85}{5}=32{,}801{,}517$ five-subsets of $V$ into $4{,}850$ orbits.

A function $\tau$ on normalized triples $\{ (a,b,c) : 2\le a<b<c<85 \}\to\{0,1\}$ defines a well-defined $G$-invariant $2$-colouring of $\binom{V}{5}$ if and only if it is invariant under:
\begin{enumerate}\setlength{\itemsep}{2pt}
\item \textbf{Anchor reversal:} $t\mapsto 1-t\pmod{83}$ on $\F_{83}$ (swapping $0$ and $1$ while fixing $83,84$);
\item \textbf{Anchor replacement (division invariance):} for each finite $w\in\{a,b,c\}$, the unique affine map sending $(0,w)\mapsto(0,1)$ while fixing $83,84$.
\end{enumerate}
In our explicit colouring (\code{witness/p83_f2_s3002_cb4.9.json}, SHA-256 \code{40a26576...0cc2bfe89}), $46{,}183$ normalized triples take colour~$0$ and $45{,}698$ take colour~$1$.

\paragraph{Reduction to $\binom{83}{4}$ normalized $6$-subsets.}
Every $6$-subset $S\subset V$ contains at least four elements of $\F_{83}$. Mapping its two smallest finite elements to $(0,1)$ via $G$ reduces the non-existence of a monochromatic $6$-subset across all $\binom{85}{6}=437{,}353{,}560$ six-subsets of $V$ to checking all $\binom{83}{4}=1{,}837{,}620$ normalized $6$-subsets $\{0,1,a,b,c,d\}$ with $2\le a<b<c<d<85$. For each such $6$-subset, its six $5$-subsets are evaluated via the bit-packed lookup table \code{rowMask} (and, for $\{1,a,b,c,d\}$, via the affine map sending $(1,a)\mapsto(0,1)$). Every normalized $6$-subset contains $5$-subsets of both colours, so no $6$-subset of $V$ is monochromatic.

\section{Formal Proof and Independent Verification}

Theorem~\ref{thm:main} is verified by four independent checks in the companion repository (\url{https://github.com/outside-context/ramsey-6-6-5}, tag \code{v1.0.0}; archival Zenodo deposit \url{https://doi.org/10.5281/zenodo.24835200}; all SHA-256 checksums recorded in \code{SHA256SUMS}):

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Artifact & Role & SHA-256 (prefix) \\
\midrule
\code{Challenge.lean} & Frozen \code{Fin 85} theorem statement & \code{b7584c91ca948238...} \\
\code{Solution.lean} & Full Lean~4 proof (0 \code{sorry}, 0 \code{native_decide}) & \code{725a1c4ed5d11bb2...} \\
\code{RamseyData.lean} & Bit-packed $\AGL(1,83)+2$ table & \code{dcad0075359792a7...} \\
\code{CheckAll.lean} & Aggregated \code{Check0}--\code{Check31} certificate & \code{a24137c8beb37934...} \\
\code{verify_independent.py} & Standalone zero-dependency Python verifier & \code{7ae06d5135705e9f...} \\
\code{witness/p83_f2_s3002_cb4.9.json} & Raw $4{,}850$-orbit witness ($91{,}881$ triples) & \code{40a265761498fa96...} \\
\code{comparator_r665_86.log} & Dual-kernel \code{comparator} replay log ($1{,}792.4$\,s) & \code{8aa6a8491e81ccbc...} \\
\bottomrule
\end{tabular}
\caption{Primary verification artifacts for Theorem~\ref{thm:main} (full $64$-hex digests in \texttt{SHA256SUMS}).}
\label{tab:hashes}
\end{table}

\begin{enumerate}\setlength{\itemsep}{2pt}
\item \textbf{Frozen Lean~4 statement and proof.} \code{Challenge.lean} states \code{Ramsey665.ramsey_6_6_5_ge_86} directly on \code{Fin 85}:
\begin{quote}\small\ttfamily
$\exists$ c : Finset (Fin 85) $\to$ Bool, $\forall$ S : Finset (Fin 85), S.card = 6 $\to$\\
\quad $\neg$ ($\forall$ e : Finset (Fin 85), e $\subseteq$ S $\to$ e.card = 5 $\to$ c e = false) $\wedge$\\
\quad $\neg$ ($\forall$ e : Finset (Fin 85), e $\subseteq$ S $\to$ e.card = 5 $\to$ c e = true)
\end{quote}
\code{Solution.lean} proves this under \code{leanprover/lean4:v4.34.1} and Mathlib~\cite{mathlib} (revision \code{d13f23b7...}) across $44$ Lean files (\code{RamseyData.lean}, \code{InvCheck0}--\code{InvCheck7}, \code{Check0}--\code{Check31}, \code{CheckAll.lean}, \code{Solution.lean}) using kernel reflexivity (\code{rfl}) only, with zero \code{sorry}, zero \code{native_decide}, and only the standard axioms \code{propext}, \code{Quot.sound}, and \code{Classical.choice}.

\item \textbf{Dual-kernel \code{comparator} verification.} Running the Lean \code{comparator} tool with \code{nanoda} enabled and permitted axioms \code{[propext, Quot.sound, Classical.choice]} (under a read-only sandbox with toolchain path allowances) checked \code{Challenge} against \code{Solution} in $1{,}792.4$\,s (exit code~$0$), reporting acceptance by both the independent \code{nanoda} kernel and the Lean default kernel.

\item \textbf{\code{leanchecker} and standalone \code{nanoda_bin}.} The compiled \code{Solution} module passes \texttt{lake env lean -DwarningAsError=true Solution.lean}, \texttt{lake env leanchecker Solution}, and an independent \code{lean4export} + \code{nanoda_bin} replay ($9{,}600$ declarations, $0$ typechecker errors, unpermitted-axiom hard error enabled).

\item \textbf{Standalone Python verifier.} \texttt{python3 -O verify\_independent.py} (no solver dependencies, no bare \code{assert}s) parses \code{invChunk} and \code{rowMask} directly from \code{RamseyData.lean}, checks all $82$ modular inverses mod~$83$, checks full $\AGL(1,83)$-invariance across all $\binom{83}{3}=91{,}881$ normalized triples, and exhaustively checks all $\binom{83}{4}=1{,}837{,}620$ normalized $6$-subsets in $0.71$\,s (\code{bad0=0}, \code{bad1=0}).
\end{enumerate}

\section{Search Method and Provenance}

The $4{,}850$-orbit colouring was found via stochastic local search (probSAT over orbit variables, seed~$3002$, $127{,}298{,}203$ flips, $c_b=4.9$) on a multi-core Linux workstation (CPU-only).

The search code, Lean~4 formalization, standalone checker, and this note were prepared with AI assistance under human direction and review. Every mathematical claim in Theorem~\ref{thm:main} is mechanically verified by Lean~4's default kernel, the independent \code{nanoda} kernel via \code{comparator}, \code{leanchecker}, and \code{verify_independent.py}.

\end{document}